\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Annulus crossings and partner distances in two-dimensional Edwards--Anderson ground states},pdfauthor={Yan Ru Pei},pdfsubject={MSC 2020: 82B44, 60K35, 82D30},pdfkeywords={Edwards--Anderson spin glass, ground states, unsatisfied edges, frustration, annulus crossings, mass transport, two-dimensional lattice}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{innerlthm}{Theorem}
\newenvironment{lthm}[1]{\renewcommand\theinnerlthm{#1}\renewcommand\theHinnerlthm{#1}\innerlthm}{\endinnerlthm}
\newtheorem{innerlcor}{Corollary}
\newenvironment{lcor}[1]{\renewcommand\theinnerlcor{#1}\renewcommand\theHinnerlcor{#1}\innerlcor}{\endinnerlcor}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\newcommand{\Zs}{\Z^2_{*}}
\newcommand{\Es}{E_{*}}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\aJ}{|J|}
\newcommand{\dE}{\partial_{\mathrm E}}
\newcommand{\Tr}{\mathcal T}
\newcommand{\Cs}{C_{*}}
\newcommand{\Hyp}{\hyperlink{hypH}{\textup{(H)}}}
\newcommand{\symdiff}{\mathbin{\triangle}}

\title{Annulus crossings and partner distances in two-dimensional Edwards--Anderson ground states}
\author{Yan Ru Pei\\[0.3em]\small Independent researcher\\\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}\quad ORCID~\href{https://orcid.org/0000-0002-6999-3691}{0000-0002-6999-3691}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24145041}{doi:10.5281/zenodo.24145041}}

\begin{document}
\maketitle

\begin{abstract}
We study the set $U$ of unsatisfied dual edges in ground states of the two-dimensional Edwards--Anderson spin glass with i.i.d.\ couplings $J$, assuming only $\Pp(J=0)=0$ and $\E|J|<\infty$, so that the $\pm J$ model is included.
For every centre $x$ and $r\ge8$ there is an event of probability at least $1-9e^{-r/4}$, depending only on the couplings within distance $2r$ of $x$, on which no ground state has more than $K$ edge-disjoint unsatisfied paths crossing the annulus between radii $r$ and $2r$; this holds on the same event for infinite-volume ground states, for ground states of finite systems containing a neighbourhood of the annulus, under free, fixed, periodic or antiperiodic boundary conditions, and for configurations in the support of zero-temperature metastates, and $K$ depends only on the law of $|J|$.
Consequently, for a ground state and a decomposition of $U$ into trails pairing up the frustrated plaquettes whose joint law with $J$ is translation invariant, the probability that the origin is frustrated and its trail has radius at least $R$ is at most $(64K+6500)R^{-2}$; a density version holds without invariance, and $U$ has at most $K$ ends.
The proof closes up crossings along two low-weight squares and applies minimality to the enclosed region, a deterministic, local form of the region flips of Tessler (at zero temperature) and of Berger and Tessler (at low temperature).
We also prove that $U$ has only finite components in translation-invariant ground states for all such laws; Tessler proved this for symmetric continuous couplings with full support, and Berger and Tessler for Gaussian couplings; we remove symmetry, continuity and full support at the cost of the moment condition $\E|J|<\infty$.
Finally, every finite simple path in $U$ is a geodesic for the weights $|J|$, the infinite-volume form of a classical fact on minimum-weight joins.
\end{abstract}

\section{Introduction}\label{sec:intro}

The Edwards--Anderson model \cite{EA} on $\Z^2$ assigns i.i.d.\ random couplings $J_{zz'}$ to the nearest-neighbour edges and the formal energy $H(\sigma)=-\sum J_{zz'}\sigma_z\sigma_{z'}$ to $\sigma\in\{\pm1\}^{\Z^2}$; a ground state is a configuration whose energy cannot be lowered by flipping finitely many spins.
In two dimensions a ground state is described by its unsatisfied edges, those with $J_{zz'}\sigma_z\sigma_{z'}<0$, drawn as dual edges \cite[\S2.1]{NS01}.
The odd-degree vertices of this dual edge set $U$ are the frustrated plaquettes, which $U$ joins in pairs much as a minimum-weight matching would \cite{Tou,BUMR,Bar}.
Tessler proved in his master's thesis, supervised by Berger, that in translation-invariant ground states with symmetric continuous couplings of full support all components of $U$ are finite \cite[Thm.~26]{Tes}, a result obtained jointly with Berger \cite[\S1.1, p.~4]{Tes}; Berger and Tessler state this for Gaussian couplings \cite[Thm.~1.7]{BT}, extend it to low positive temperature \cite[Thm.~1.5]{BT}, and note that many quantitative questions can be asked \cite[\S3, p.~19]{BT}.
We prove quantitative bounds on the geometry of $U$ for every coupling law with $\Pp(J=0)=0$ and $\E|J|<\infty$: outside an event of probability at most $9e^{-r/4}$, at most $K$ edge-disjoint unsatisfied paths cross the annulus between radii $r$ and $2r$ around a given point, where $K$ depends only on the law of $|J|$, simultaneously for all ground states and boundary conditions (Theorem~\ref{thm:A}); and in translation-invariant ground states, with partners chosen in a translation-invariant way, the probability that the origin is a frustrated plaquette whose trail reaches distance $R$ is $O(R^{-2})$ (Theorem~\ref{thm:B}).
A related argument, which bounds the unsatisfied paths through a square by the weight of its boundary, shows that in translation-invariant ground states every component of $U$ is finite for all such laws (Theorem~\ref{thm:E}).

\subsection{Setting}\label{sec:setting}

\paragraph{Lattices and couplings.}
Let $\Zs=\Z^2+(\frac12,\frac12)$ be the dual lattice and $\Es$ its set of nearest-neighbour edges.
Every primal edge $b$ crosses exactly one dual edge $b^*$, and we index the couplings by dual edges: $J=(J_e)_{e\in\Es}$ is i.i.d.\ with
\[
\hypertarget{hypH}{}\Pp(J_e=0)=0\qquad\text{and}\qquad m_1:=\E|J_e|<\infty .\tag*{(H)}
\]
No symmetry, continuity or unboundedness is assumed.
For $X\subseteq\Es$ let $\aJ(X)=\sum_{e\in X}|J_e|$ and let $\partial X$ be the set of vertices of odd degree in $X$; $X$ is \emph{even} if $\partial X=\emptyset$.
With $\nrm{\cdot}$ the $\ell^\infty$ norm, $x\in\Zs$ and an integer $k\ge0$, let $B_x(k)=\{y\in\Zs:\nrm{y-x}\le k\}$ and $Q_k(x)=\{y\in\Zs:\nrm{y-x}=k\}$; for $k\ge1$ let $\Gamma_k(x)$ be the set of dual edges with both endpoints in $Q_k(x)$, which is the simple cycle of length $8k$ through $Q_k(x)$.
A dual path or edge set \emph{lies in} $B_x(k)$ if all its vertices do.
We write $o=(\frac12,\frac12)$ for the origin of $\Zs$, and $e_1=(1,0)$, $e_2=(0,1)$ for the unit vectors.

\paragraph{Unsatisfied edges and ground states.}
For $\sigma\in\{\pm1\}^{\Z^2}$ and finite $A\subset\Z^2$, let $\sigma^A$ be $\sigma$ reversed on $A$ and $\dE A$ the set of primal edges with exactly one endpoint in $A$; then
\begin{equation}\label{eq:dH}
\Delta H_\sigma(A)=H(\sigma^A)-H(\sigma)=2\sum_{b=\{z,z'\}\in\dE A}J_{b^*}\sigma_z\sigma_{z'} .
\end{equation}
The \emph{unsatisfied set} is $U=U(J,\sigma)=\{b^*:\ b=\{z,z'\},\ J_{b^*}\sigma_z\sigma_{z'}<0\}$.
A dual vertex is a \emph{frustrated plaquette} if the product of the couplings on its four dual edges is negative; $F=F(J)$ is the set of these, and $\partial U=F$ when no coupling vanishes (Lemma~\ref{lem:gs}(c)).
For an integer $\rho\ge1$, $\sigma$ is \emph{minimal in $B_x(\rho)$} if $\Delta H_\sigma(A)\ge0$ for all $A\subseteq\{z\in\Z^2:\nrm{z-x}<\rho\}$, and an (infinite-volume) \emph{ground state} if $\Delta H_\sigma(A)\ge0$ for all finite $A$.
This non-strict notion contains the ground states of \cite[Def.~1.3]{BT}, which are unique minimisers in every finite set, and is the condition \cite[(3.2), p.~24]{Tes}.

\paragraph{Crossings and constants.}
For an integer $r\ge1$, a \emph{crossing} of the annulus $A_x(r,2r)$ is a simple dual path whose first vertex lies in $B_x(r)$ and whose last vertex $y$ has $\nrm{y-x}\ge2r$; $N_x(r)=N_x(r;J,\sigma)$ is the largest number of pairwise edge-disjoint crossings contained in $U(J,\sigma)$.
Since $\theta\mapsto\E e^{-\theta|J|}$ is continuous, equals $1$ at $0$ and decreases to $\Pp(J=0)=0$, the number $\theta^*=\min\{\theta\ge0:\E e^{-\theta|J|}\le e^{-3}/16\}$ is finite and positive.
Set
\begin{equation}\label{eq:K}
a=1/\theta^*,\qquad M=16e\,m_1,\qquad K=1+\lfloor 2M/a\rfloor .
\end{equation}
$K$ depends only on the law of $|J|$ and is invariant under $J\mapsto\lambda J$ for every $\lambda\ne0$; for $\pm J$ couplings all results below that involve $K$ hold with $K=13$ (Remark~\ref{rem:bounded}), and for standard Gaussian couplings $K\approx1.8\times10^4$ (Remark~\ref{rem:gauss}).
These constants are not optimised.

\subsection{Annulus crossings and partner distances}\label{sec:main}

\begin{lthm}{A}[Annulus crossings]\label{thm:A}
Assume \Hyp.
For every $x\in\Zs$ and every integer $r\ge8$ there is an event $G_x(r)$, measurable with respect to the variables $|J_e|$ with $e$ lying in $B_x(2r)$, such that
\[
\Pp(G_x(r))\ge1-9e^{-r/4},
\]
and on $G_x(r)$ we have $N_x(r;J,\sigma)\le K$ for every $\sigma$ that is minimal in $B_x(2r)$.
In particular, on the same event $G_x(r)$ the bound $N_x(r)\le K$ holds for
\begin{enumerate}
\item[(i)] every infinite-volume ground state;
\item[(ii)] every ground state of a finite-volume system whose free spins include $\{z\in\Z^2:\nrm{z-x}<2r+1\}$, with free or fixed boundary conditions, the boundary spins possibly depending on $J$; and every ground state on a torus of side at least $4r+4$ containing $B_x(2r)$, with periodic or antiperiodic boundary conditions, where for antiperiodic boundary conditions $U$ is defined with the sign-twisted couplings (Remark~\ref{rem:finite});
\item[(iii)] every configuration in the support of a zero-temperature metastate (Remark~\ref{rem:meta}).
\end{enumerate}
\end{lthm}

By a union bound, the conclusion holds simultaneously for all centres $x$ in a box of radius $L$ with probability at least $1-9(2L+1)^2e^{-r/4}$.

To pair up frustrated plaquettes we split $U$ into trails.
For $J$ without zero couplings and $\sigma$ a ground state, $U$ is a forest (Lemma~\ref{lem:gs}(d)).
A \emph{transition system} for $U$ chooses at every dual vertex $v$ a matching of the edges of $U$ at $v$ that leaves exactly $\deg_U(v)\bmod 2$ of them unmatched.
Following matched pairs of edges produces maximal \emph{trails}.
They partition $U$; each is a simple path, either finite with both endpoints in $F$, or a ray starting in $F$, or bi-infinite; and each $p\in F$ is an endpoint of exactly one trail $\pi_p$ (Lemma~\ref{lem:trails}).
A \emph{trail decomposition} of $U$ is the partition of $U$ into the maximal trails of some transition system.
If $\pi_p$ is finite, its other endpoint is the \emph{partner} of $p$.
The \emph{radius} of the trail of $p$ is
\[
D(p)=\sup_{v\in\pi_p}\nrm{v-p}\in[1,\infty],
\]
which is at least the distance from $p$ to its partner, and is infinite exactly when $\pi_p$ is a ray.

\begin{lthm}{B}[Partner-distance tail]\label{thm:B}
Let $(J,\sigma,\Tr)$ be random, with a law invariant under the translations of $\Zs$ by $\Z^2$, such that $J$ is i.i.d.\ with a law satisfying \Hyp, $\sigma$ is almost surely an infinite-volume ground state for $J$, and $\Tr$ is almost surely a trail decomposition of $U(J,\sigma)$.
Then for every $R\ge1$,
\begin{equation}\label{eq:tail}
\Pp\big(o\in F,\ D(o)\ge R\big)\le \Cs R^{-2},\qquad \Cs=64K+6500 .
\end{equation}
Hence almost surely no trail of $\Tr$ is a ray, so every frustrated plaquette has a partner, and $\E[D(o)^\alpha;\,o\in F]<\infty$ for every $\alpha<2$.
\end{lthm}

Deterministic translation-covariant transition rules, or independent uniform choices at each vertex, give such laws once $(J,\sigma)$ is translation invariant (Remark~\ref{rem:examples}), and translation-invariant laws of $(J,\sigma)$ exist (Remark~\ref{rem:exist}).
Without invariance, the same bound holds for densities, for every ground state at once.

\begin{lthm}{B$'$}[Density bound without invariance]\label{thm:Bp}
Assume \Hyp.
Almost surely, simultaneously for every $R\ge64$, every infinite-volume ground state $\sigma$ and every trail decomposition of $U(J,\sigma)$,
\[
\limsup_{L\to\infty}\ (2L+1)^{-2}\,\#\{p\in F\cap B_o(L):\ D(p)\ge R\}\ \le\ \Cs R^{-2}.
\]
\end{lthm}

In finite volume the bound takes the following form.
Here $U$ is a set of edges of the dual graph of the finite system, and need not be a forest (on a torus it may contain non-contractible cycles).
Transition systems, trails and $D(p)$ are defined as before; a trail is then a walk that may revisit vertices.

\begin{lcor}{C}[Finite volume]\label{cor:C}
Assume \Hyp.
Let $R\ge1$, $r=\lfloor R/8\rfloor$ and $c\in\Zs$.
Consider a square box of spins with free or fixed boundary conditions (the boundary spins possibly depending on $J$) whose free spins include $\{z\in\Z^2:\nrm{z-c}<2r+1\}$, or a torus of side at least $4r+4$ containing $B_c(2r)$ with periodic or antiperiodic boundary conditions.
Then
\[
\E\Big[\max_{\sigma,\Tr}\ \#\{p\in F\cap B_c(r):\ D(p)\ge R\}\Big]\ \le\ K+9(2r+1)^2e^{-r/4},
\]
where the maximum is over the ground states $\sigma$ of the system and the trail decompositions $\Tr$ of $U(\sigma)$, $D(p)$ is measured with the $\ell^\infty$ distance of the plane or of the torus, and a trail that visits the outer face of the dual graph (if it has one) has $D=\infty$.
\end{lcor}

The \emph{ends} of a forest are the classes of its rays, two rays being equivalent if they share a tail.

\begin{lcor}{D}[Few ends]\label{cor:D}
Assume \Hyp.
Almost surely, for every infinite-volume ground state $\sigma$, the forest $U(J,\sigma)$ has at most $K$ ends; in particular it has at most $K$ infinite components.
\end{lcor}

Theorem~\ref{thm:B} needs the joint law of $(J,\sigma,\Tr)$ to be translation invariant; Theorems~\ref{thm:A}, \ref{thm:Bp} and Corollaries~\ref{cor:C}, \ref{cor:D} need no invariance.
The tail exponent $2$ in \eqref{eq:tail} is the exponent produced by the method, not a claim about the truth.

\subsection{Finite components, bridges and geodesics}\label{sec:further}

\begin{lthm}{E}[Finite components for general couplings]\label{thm:E}
Let $(J,\sigma)$ be random with a translation-invariant law, such that $J$ is i.i.d.\ with a law satisfying \Hyp{} and $\sigma$ is almost surely an infinite-volume ground state.
Then almost surely every connected component of $U(J,\sigma)$ is finite.
\end{lthm}

For Gaussian couplings this is \cite[Thm.~1.7]{BT}, and for symmetric continuous couplings with full support it is \cite[Thm.~26, p.~27]{Tes} (the standing assumptions are on \cite[pp.~24--26]{Tes}).
Theorem~\ref{thm:E} holds in translation-invariant ground states for every law satisfying \Hyp: it removes symmetry, continuity and full support, at the cost of the moment condition $\E|J|<\infty$, and in particular it covers the $\pm J$ model and other atomic laws.
Call \emph{bridges} of a square the unsatisfied simple paths inside it that start and end on its boundary and use no boundary edge (the paths $\beta$ of Proposition~\ref{prop:bridge} below).
The Gaussian input in \cite{BT} is the bookkeeping event that the bridges of a large square are heavy and its boundary is light, which has probability larger than order $(\log N)/N$ for squares of side $N$ and is obtained from Gaussian large deviations \cite[(10), p.~15; Lemma~2.5, Cor.~2.6]{BT}.
For couplings bounded away from $0$ and $\infty$, such as $\pm J$ couplings, the region argument of \cite[proof of Thm.~26]{Tes} together with \cite[Lemma~2.15]{BT} already suffices (Tessler remarks this for couplings bounded away from $0$ \cite[p.~27]{Tes}); the gain here is that a first moment suffices.
Under the hypotheses of Theorem~\ref{thm:B}, Theorem~\ref{thm:E} shows that every trail is finite, and Theorem~\ref{thm:B} quantifies how far the trails reach.
The proof rests on the following deterministic consequence of minimality (Proposition~\ref{prop:bridge}); we also record a second one (Proposition~\ref{prop:geo}), which is not used in the proofs.
Both may be of independent use.

\begin{proposition}[Bridge budget]\label{prop:bridge}
Let $x\in\Zs$, let $t\ge1$ be an integer and let $\sigma$ be minimal in $B_x(t)$.
Let $W$ be the union of the edge sets of all simple dual paths $\beta\subseteq U$ that lie in $B_x(t)$, have both endpoints in $Q_t(x)$, and have no edge in $\Gamma_t(x)$.
Then
\[
2\,\aJ(W)\le\aJ(\Gamma_t(x)).
\]
\end{proposition}

\begin{proposition}[Unsatisfied paths are geodesics]\label{prop:geo}
Let $\beta\subseteq U$ be a finite simple dual path from $u$ to $v$, and $\beta'$ any simple dual path from $u$ to $v$.
If $\sigma$ is an infinite-volume ground state, or if $\sigma$ is minimal in some $B_x(\rho)$ in which $\beta$ and $\beta'$ both lie, then $\aJ(\beta)\le\aJ(\beta')$.
\end{proposition}

Proposition~\ref{prop:bridge} says that the bridges of a square, the unsatisfied paths that enter it from its boundary and leave it again, weigh at most half of the boundary.
Its proof sums the minimality inequalities of the regions into which the bridges cut the square.
Tessler sums the region inequalities over all regions in the same way \cite[proof of Thm.~26, pp.~27--28]{Tes}, while Berger and Tessler flip one colour class \cite[\S2.5]{BT}; Proposition~\ref{prop:bridge} records the resulting inequality deterministically for every configuration minimal in the box.
Tessler's proof of \cite[Thm.~26]{Tes} and Berger and Tessler's proof of their positive-temperature theorem \cite[\S2.5]{BT} show that in a translation-invariant forest with infinite components the bridges of a large square carry superlinearly many edges, and then use the law of the couplings to make these bridges heavy \cite[Lemma~27, p.~28]{Tes}, \cite[Lemma~2.5, Cor.~2.6]{BT}.
Proposition~\ref{prop:bridge} and a lattice-animal estimate bound the number of bridge edges directly, by $O(t)$ in expectation, with no assumption on the law beyond \Hyp.

Proposition~\ref{prop:geo} is not new in substance: it is the infinite-volume form of a classical fact on $T$-joins, the sets of edges whose odd-degree vertices form a given set $T$.
By Guan's criterion \cite{Guan} (see \cite[\S2]{SS}), a $T$-join has minimum weight if and only if no cycle has more weight inside it than outside it, and then each path contained in it is a shortest path between its endpoints.
Lemma~\ref{lem:gs}(b) below is this criterion for the finite even sets lying in a box, and Proposition~\ref{prop:geo} follows from it in the classical way.

\subsection{Relation to earlier work}\label{sec:lit}

Theorems~\ref{thm:A} and~\ref{thm:B} are quantitative statements about the geometry of $U$ of the kind Berger and Tessler leave open \cite[\S3, p.~19]{BT}; their own example there is the density of unsatisfied edges, which we do not address.
We are not aware of earlier quantitative bounds on annulus crossings or partner distances for Edwards--Anderson ground states.
Our results are at zero temperature only, whereas \cite[Thm.~1.5]{BT} reaches low positive temperature.
Theorem~\ref{thm:A} is local: its event depends on the couplings in a box, and its conclusion holds for every configuration that is minimal in that box, whatever the boundary condition and with no invariance.
This covers configurations drawn from zero-temperature metastates \cite[\S2.1]{NS01}, the zero-temperature form of the metastates of Aizenman and Wehr \cite{AW} and Newman and Stein \cite{NS97}.

The mechanism of Theorem~\ref{thm:A} is a deterministic, local form of the region flips of Tessler \cite[proof of Thm.~26]{Tes} (at zero temperature) and of Berger and Tessler \cite[\S2.5]{BT} (at low temperature), who flip the regions of a large square cut out by unsatisfied paths.
Closing up long paths by short connectors and comparing energies goes back at least to the rung argument of Newman and Stein \cite[p.~4 and Props.~2--3]{NS01}, who flip a region bounded by two segments of adjacent domain walls and two short rungs between them.
The proofs of \cite{Tes,BT} then rely on translation invariance: a translation-invariant union of bi-infinite unsatisfied paths, if nonempty, has positive density, and a translation-invariant one-ended forest has superlinearly many bridge edges by a mass-transport argument \cite[Thm.~22, p.~21]{Tes}, \cite[Lemma~2.15, p.~13]{BT}, the latter citing Bramson, Zeitouni and Zerner \cite{BZZ}.
We use the same two inputs in the proof of Theorem~\ref{thm:E}, with the mass transport written out in the form needed (Lemma~\ref{lem:mtp}); the Burton--Keane argument \cite{BK} behind \cite[Lemma~2.14]{BT} is not needed.

Theorem~\ref{thm:B} is the spin-glass analogue of a tail bound of Holroyd, Janson and Wästlund for matchings.
For translation-invariant $\gamma$-minimal one-colour matchings (in their sense) of a Poisson process in $\R^d$ with $\gamma<1$, which locally minimise the sum of $\gamma$-th powers of the edge lengths, they prove $\Pp^*(X>x)<cx^{-d}$ for the matching distance $X$, where $\Pp^*$ is the Palm distribution, under which the origin is a typical point of the process \cite[Thm.~37, p.~40]{HJW}.
Their proof counts the points of a ball whose matching edge is long and shows there is at most one, using a quasistability property \cite[Prop.~28, p.~29]{HJW} that is stated for $\gamma<1$.
The final counting step of our proof is the same, with Theorem~\ref{thm:A} playing the role of quasistability; the ground-state problem is of $\gamma=1$ type, since $U$ locally minimises the total $|J|$-length of the paths joining the frustrated plaquettes.

The lattice-animal estimate (Lemma~\ref{lem:animal}) is an elementary relative of Kesten's bound on light long paths \cite[Prop.~5.8]{Kes}, stated in \cite[Thm.~1.5, p.~4]{DHS} under $\Pp(J=0)<p_c$, where $p_c=\frac12$ is the critical probability of bond percolation on $\Z^2$; we use it only under $\Pp(J=0)=0$ and include the short proof.

\subsection{The idea}\label{sec:idea}

\paragraph{Ground states as locally minimal joins.}
By \eqref{eq:dH}, flipping a finite set $A$ changes the energy by $2(\aJ(C\setminus U)-\aJ(C\cap U))$, where $C$ is the set of dual edges crossing $\dE A$; every finite even set of dual edges arises this way (Lemma~\ref{lem:cut}).
So minimality says that no finite even set $C$ has more weight inside $U$ than outside it (Lemma~\ref{lem:gs}(b)).
Equivalently, $U$ is a locally minimal set of dual edges with odd-vertex set $F$ for the weights $|J|$, which is the local, infinite-volume form of Guan's criterion for minimum-weight $T$-joins \cite{Guan,SS}.
In a finite planar system this is the classical description of a ground state by a minimum-weight matching of the frustrated plaquettes along paths of unsatisfied edges \cite{Tou,BUMR,Bar}.

\paragraph{Rerouting across an annulus.}
Suppose $m$ edge-disjoint unsatisfied paths cross $A_x(r,2r)$.
Choose an inner square $\Gamma_s$ with $r\le s<\frac54r$ and an outer square $\Gamma_t$ with $\frac74r<t\le2r$, each of weight at most $Mr$.
By Markov's inequality and the independence of the $\lfloor r/4\rfloor$ candidate squares, this choice fails with probability at most $2e^{-\lfloor r/4\rfloor}$ (Lemma~\ref{lem:squares}); this is where $\E|J|<\infty$ enters.
Cut each crossing to a segment running from $\Gamma_s$ to $\Gamma_t$ through the region between them, and keep an even number $m'\ge m-1$ of the segments.
Their union $\Pi$ has an even number of odd vertices on each square, so each square contains a union of arcs ($X_S\subseteq\Gamma_s$, $X_T\subseteq\Gamma_t$) with exactly these odd vertices and at most half the weight of the square: list the endpoints in cyclic order and take every other arc between consecutive endpoints, whichever of the two choices is lighter (Lemma~\ref{lem:arc}).
Then $C=\Pi\cup X_S\cup X_T$ is even (Figure~\ref{fig:reroute}), and minimality gives
\[
\aJ(\Pi)\le\aJ(X_S)+\aJ(X_T)\le\tfrac12\big(\aJ(\Gamma_s)+\aJ(\Gamma_t)\big)\le Mr .
\]
Each segment has at least $r/2$ edges, and with probability $1-O(r^2e^{-r})$ every path of $\lceil r/2\rceil$ edges in $B_x(2r)$ weighs at least $ar/2$ (Lemma~\ref{lem:animal}); this is where $\Pp(J=0)=0$ enters.
Hence $m'\le2M/a$ and $m\le K$.
Nothing in the argument uses $\sigma$ beyond its minimality in $B_x(2r)$, so one event serves all ground states and boundary conditions.

One might instead try to join the crossings in pairs into simple cycles, which fails when crossings interleave.
Taking the mod-$2$ union and closing it up on each square separately needs only the parity of the number of endpoints on that square; if the number of crossings is odd, one of them is discarded.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.85,line width=0.5pt]
\fill[gray!18] (1.5,0.5) -- (2.0,0.5) -- (2.0,0.0) -- (2.6,0.0) -- (2.6,0.8) -- (3.0,0.8) -- (3.0,1.2) -- (3.5,1.2) -- (3.5,3.5) -- (-1.0,3.5) -- (-1.0,3.1) -- (-0.6,3.1) -- (-0.6,2.8) -- (-1.2,2.8) -- (-1.2,2.1) -- (-0.5,2.1) -- (-0.5,1.5) -- (1.5,1.5) -- cycle;
\draw[gray] (-1.5,-1.5) rectangle (1.5,1.5);
\draw[gray] (-3.5,-3.5) rectangle (3.5,3.5);
\draw[blue!70!black,line width=2pt] (1.5,0.5) -- (1.5,1.5) -- (-0.5,1.5);
\draw[blue!70!black,line width=2pt] (3.5,1.2) -- (3.5,3.5) -- (-1.0,3.5);
\draw[red!75!black,line width=1.2pt] (1.5,0.5) -- (2.0,0.5) -- (2.0,0.0) -- (2.6,0.0) -- (2.6,0.8) -- (3.0,0.8) -- (3.0,1.2) -- (3.5,1.2);
\draw[red!75!black,line width=1.2pt] (-0.5,1.5) -- (-0.5,2.1) -- (-1.2,2.1) -- (-1.2,2.8) -- (-0.6,2.8) -- (-0.6,3.1) -- (-1.0,3.1) -- (-1.0,3.5);
\draw[red!75!black,line width=1.2pt,dashed] (-1.5,-0.5) -- (-2.2,-0.5) -- (-2.2,-1.4) -- (-2.9,-1.4) -- (-2.9,-0.9) -- (-3.5,-0.9);
\foreach \p in {(1.5,0.5),(-0.5,1.5),(3.5,1.2),(-1.0,3.5),(-1.5,-0.5),(-3.5,-0.9)} \fill \p circle (1.6pt);
\fill (0,0) circle (1.6pt) node[below right] {\footnotesize $x$};
\node[gray] at (-1.15,-1.15) {\footnotesize $\Gamma_s$};
\node[gray] at (-3.05,-3.15) {\footnotesize $\Gamma_t$};
\node[red!75!black] at (2.35,-0.35) {\footnotesize $\pi'_1$};
\node[red!75!black] at (-1.6,2.45) {\footnotesize $\pi'_2$};
\node[blue!70!black] at (0.55,1.85) {\footnotesize $X_S$};
\node[blue!70!black] at (1.5,3.85) {\footnotesize $X_T$};
\node at (1.0,2.6) {\footnotesize $A$};
\end{tikzpicture}
\caption{Rerouting across an annulus (not to scale). Two crossing segments $\pi'_1,\pi'_2$ (solid) run from the inner square $\Gamma_s$ to the outer square $\Gamma_t$ and are closed up by arcs $X_S\subseteq\Gamma_s$ and $X_T\subseteq\Gamma_t$ (thick). The even set $C=\pi'_1\cup\pi'_2\cup X_S\cup X_T$ bounds the shaded region $A$. Flipping $A$ does not lower the energy, so the unsatisfied segments weigh no more than the arcs, which weigh at most half of the two squares. A third crossing (dashed) would leave an odd number of endpoints on each square and is discarded.}
\label{fig:reroute}
\end{figure}

\paragraph{From crossings to partners.}
If $p\in F\cap B_x(r)$ has $D(p)\ge8r$, the initial segment of its trail up to its first vertex at distance $2r$ from $x$ is a crossing, and distinct such $p$ give edge-disjoint crossings.
So on $G_x(r)$ at most $K$ frustrated plaquettes in a box of side $2r+1$ have trail radius at least $8r$.
Averaging over the box and using translation invariance gives $\Pp(o\in F,D(o)\ge R)\le K(2r+1)^{-2}+\Pp(G_o(r)^c)$ with $r=\lfloor R/8\rfloor$, which is \eqref{eq:tail}.

\paragraph{Finite components.}
Proposition~\ref{prop:bridge} and Lemma~\ref{lem:animal} bound the expected number of edges on bridges of a square of side $2t+1$ by $O(t)$ (Lemma~\ref{lem:Wsize}).
A translation-invariant family of bi-infinite unsatisfied paths would put of order $t^2$ edges on such bridges, and a translation-invariant one-ended infinite forest puts of order $t\log t$ vertices on them, by mass transport.
Both contradict $O(t)$.

\subsection{Organisation}
Section~\ref{sec:prelim} relates minimality to even sets and introduces trails.
Section~\ref{sec:estimates} proves the two estimates on the couplings.
Section~\ref{sec:A} proves Theorem~\ref{thm:A} and treats boundary conditions and metastates.
Section~\ref{sec:B} proves Theorems~\ref{thm:B}, \ref{thm:Bp} and Corollaries~\ref{cor:C}, \ref{cor:D}.
Section~\ref{sec:bridge} proves Propositions~\ref{prop:bridge} and~\ref{prop:geo}, and Section~\ref{sec:E} proves Theorem~\ref{thm:E}.
Section~\ref{sec:remarks} gives an explicit example, the Gaussian constants, and open problems.

\section{Even sets, unsatisfied edges and trails}\label{sec:prelim}

The first lemma identifies the sets of dual edges that can be produced by flipping a finite set of spins; it is the planar duality between cuts and even sets, proved here to keep track of the box in which the flip takes place.

\begin{lemma}[Even sets are cuts]\label{lem:cut}
Let $x\in\Zs$, let $k\ge1$ be an integer and let $C$ be a finite even set of dual edges lying in $B_x(k)$.
Then there is $A\subseteq\{z\in\Z^2:\nrm{z-x}<k\}$ such that $\dE A=\{b:\ b^*\in C\}$.
\end{lemma}

\begin{proof}
Write $\nrm{y}_x=\nrm{y-x}$.
Let $\Sigma$ be the subgraph of $\Z^2$ induced by $\{z:\nrm{z}_x\le k+\frac32\}$, an $m\times m$ grid with $m=2k+4$.
It is connected, with $m^2$ vertices and $2m(m-1)$ edges, so its cycle space over $\mathrm{GF}(2)$ has dimension $2m(m-1)-m^2+1=(m-1)^2$, the number of unit squares of $\Sigma$.
The boundaries of the unit squares are linearly independent: in a nonempty sum of square boundaries, the top side of a square in the highest occupied row belongs to no other square of the sum.
Hence they form a basis of the cycle space.

Every edge $e\in C$ has both endpoints of norm at most $k$, so the primal edge crossing it has both endpoints of norm at most $k+\frac12$ and is an edge of $\Sigma$.
The unit square of $\Sigma$ centred at a dual vertex $p$ has as its sides the primal edges crossing the four dual edges at $p$, so exactly $\deg_C(p)$ of its sides cross $C$, an even number.
Since square boundaries span the cycle space, every closed walk in $\Sigma$ crosses $C$ an even number of times.
Fix $z_0$ with $\nrm{z_0}_x=k+\frac32$ and let $f(z)\in\{0,1\}$ be the parity of the number of edges crossing $C$ on a walk in $\Sigma$ from $z$ to $z_0$; it does not depend on the walk.
Across a primal edge $b$ of $\Sigma$, $f$ changes exactly when $b^*\in C$.

A primal edge $b$ with both endpoints of norm at least $k+\frac12$ crosses a dual edge with an endpoint of norm at least $k+1$.
Indeed, let $b$ be horizontal with endpoints $x+(\alpha,\gamma)$ and $x+(\alpha+1,\gamma)$, so that $b^*$ joins $x+(\alpha+\frac12,\gamma\pm\frac12)$.
If $|\gamma|\ge k+\frac12$, one of $\gamma\pm\frac12$ has absolute value $|\gamma|+\frac12\ge k+1$.
Otherwise $|\alpha|,|\alpha+1|\ge k+\frac12$; since $k\ge1$ they have the same sign, and then $|\alpha+\frac12|\ge k+1$.
Vertical edges are symmetric.
Such dual edges are not in $C$, and the ring $\{z:k+\frac12\le\nrm{z}_x\le k+\frac32\}$ is connected in $\Sigma$, so $f=0$ on it.
Let $A=f^{-1}(1)\subseteq\{z:\nrm{z}_x\le k-\frac12\}$.
Every primal edge with an endpoint in $A$ has its other endpoint of norm at most $k+\frac12$, so it is an edge of $\Sigma$, and it lies in $\dE A$ exactly when $f$ changes across it, that is, when it crosses $C$.
\end{proof}

\begin{lemma}[Minimality and unsatisfied edges]\label{lem:gs}
Let $J$ and $\sigma$ be arbitrary.
\begin{enumerate}
\item[(a)] For finite $A\subset\Z^2$ and $C=\{b^*:b\in\dE A\}$ we have $\Delta H_\sigma(A)=2\big(\aJ(C\setminus U)-\aJ(C\cap U)\big)$.
\item[(b)] If $\sigma$ is minimal in $B_x(\rho)$, then $\aJ(C\cap U)\le\aJ(C\setminus U)$ for every finite even set $C$ of dual edges lying in $B_x(\rho)$. If $\sigma$ is an infinite-volume ground state, this holds for every finite even $C\subseteq\Es$.
\item[(c)] If no coupling vanishes, then $\partial U=F$.
\item[(d)] If no coupling on the edges in $B_x(\rho)$ vanishes and $\sigma$ is minimal in $B_x(\rho)$, then $U$ contains no cycle lying in $B_x(\rho)$. If no coupling vanishes and $\sigma$ is an infinite-volume ground state, $U$ is a forest.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Flipping $A$ reverses $\sigma_z\sigma_{z'}$ exactly on the edges of $\dE A$, and for such an edge $J_{b^*}\sigma_z\sigma_{z'}$ equals $-|J_{b^*}|$ if $b^*\in U$ and $|J_{b^*}|$ otherwise.
Insert this into \eqref{eq:dH}.
(b) By Lemma~\ref{lem:cut} with $k=\rho$, $C=\{b^*:b\in\dE A\}$ for some $A\subseteq\{z:\nrm{z-x}<\rho\}$, and $\Delta H_\sigma(A)\ge0$; apply (a).
For a ground state, every finite $C$ lies in some $B_x(\rho)$.
(c) The four dual edges at $p$ cross the four sides of the unit square centred at $p$, with corners $z_1,\dots,z_4$ in cyclic order.
The product of the four numbers $J\sigma_{z_i}\sigma_{z_{i+1}}$ equals the product of the four couplings, since each spin appears twice.
The number of negative factors is $\deg_U(p)$, so $\deg_U(p)$ is odd exactly when $p\in F$.
(d) A simple cycle $C\subseteq U$ lying in $B_x(\rho)$ is even, and (b) gives $0<\aJ(C)=\aJ(C\cap U)\le\aJ(C\setminus U)=0$.
\end{proof}

Part (c) is the parity observation of \cite[Rem.~1.6, p.~4]{BT}, and the forest property in (d) is \cite[Lemma~24, p.~26]{Tes}.

The next lemma closes up a set of points on a cycle at half the cost of the cycle.

\begin{lemma}[Arcs]\label{lem:arc}
Let $\Gamma$ be a cycle with edge weights $w\ge0$ and let $Y\subseteq V(\Gamma)$ have even size.
Then there is $X\subseteq E(\Gamma)$ with $\partial X=Y$ and $w(X)\le w(\Gamma)/2$.
\end{lemma}

\begin{proof}
If $Y=\emptyset$ take $X=\emptyset$.
Otherwise list $Y=\{v_1,\dots,v_{2j}\}$ in cyclic order and let $\alpha_i$ be the arc of $\Gamma$ from $v_i$ to $v_{i+1}$ (indices modulo $2j$).
The arcs partition $E(\Gamma)$.
Each $v_i$ is an endpoint of exactly one odd-indexed and one even-indexed arc, and every other vertex has degree $0$ or $2$ in each union, so $X_{\mathrm{odd}}=\bigcup_i\alpha_{2i-1}$ and $X_{\mathrm{even}}=\bigcup_i\alpha_{2i}$ both have $\partial X=Y$.
Their weights sum to $w(\Gamma)$; take the lighter.
\end{proof}

\begin{lemma}[Trails]\label{lem:trails}
Let $U$ be a forest of dual edges and fix a transition system for $U$.
The maximal trails partition $U$.
Each is a simple path, either finite with two distinct endpoints in $\partial U$, or a ray starting at a point of $\partial U$, or bi-infinite, and each $p\in\partial U$ is an endpoint of exactly one trail.
\end{lemma}

\begin{proof}
Let $\mathcal L$ be the graph on the edge set of $U$ in which $e\sim f$ when $e$ and $f$ are matched at a common endpoint.
Since $\Zs$ has no parallel edges, each $e$ has at most one partner at each of its two endpoints, so $\mathcal L$ has maximum degree $2$.
Its components are finite paths, one- or two-sided infinite paths and finite cycles; these are the maximal trails, which therefore partition $U$.
Along a trail, consecutive edges are distinct and share a vertex, so traversing a trail gives a walk $(u_i)$ in $U$ without backtracking ($u_{i+1}\ne u_{i-1}$; for a cyclic component of $\mathcal L$, indices are taken cyclically).
Such a walk has no repeated vertex: if $u_i=u_j$ with $j-i\ge1$ minimal, then $j-i\ne1$ because there are no loops, $j-i\ne2$ because there is no backtracking, and for $j-i\ge3$ the vertices $u_i,\dots,u_j$ form a cycle in $U$.
In particular $\mathcal L$ has no cyclic components, and every trail is a simple path.
A trail ends at $v$ through an edge left unmatched at $v$; such an edge exists exactly when $\deg_U(v)$ is odd, and it is then unique.
Hence each $p\in\partial U$ is an endpoint of exactly one trail, and all endpoints lie in $\partial U$.
\end{proof}

\section{Two estimates on the couplings}\label{sec:estimates}

\begin{lemma}[Light lattice animals are rare]\label{lem:animal}
Assume $\Pp(J=0)=0$ and let $a$ be as in \eqref{eq:K}.
For every $v\in\Zs$ and $n\ge1$,
\[
\Pp\big(\exists\ \text{connected } G\subseteq\Es \text{ with } |G|=n,\ v\in V(G),\ \aJ(G)<an\big)\le e^{-2n}.
\]
Consequently, for $n_0\ge1$, the probability that some connected $G\ni v$ has $|G|\ge n_0$ and $\aJ(G)<a|G|$ is at most $1.16\,e^{-2n_0}$.
\end{lemma}

\begin{proof}
Doubling every edge of a connected $G$ with $n$ edges gives a connected multigraph with all degrees even; an Euler circuit of it from $v$ is a closed walk of length $2n$ that determines $G$.
There are at most $4^{2n}=16^n$ such walks, so at most $16^n$ such $G$ (this is the counting argument of \cite[Lemma~2.4, p.~6]{BT}).
For a fixed $G$, by Chebyshev's exponential inequality with $\theta^*=1/a$,
\[
\Pp(\aJ(G)<an)\le e^{\theta^*an}\big(\E e^{-\theta^*|J|}\big)^n\le e^n\big(e^{-3}/16\big)^n=16^{-n}e^{-2n}.
\]
A union bound over the at most $16^n$ sets gives the first claim, and summing over $n\ge n_0$ gives the second, since $1/(1-e^{-2})<1.16$.
\end{proof}

\begin{lemma}[Cheap squares]\label{lem:squares}
Assume \Hyp{} and let $M$ be as in \eqref{eq:K}.
For an integer $r\ge8$ let $I_r=\{r,\dots,r+\lfloor r/4\rfloor-1\}$ and $O_r=\{2r-\lfloor r/4\rfloor+1,\dots,2r\}$.
Then for every $x\in\Zs$,
\[
\Pp\Big(\min_{k\in I_r}\aJ(\Gamma_k(x))>Mr\Big)\le e^{-\lfloor r/4\rfloor},
\]
and the same holds with $O_r$ in place of $I_r$.
\end{lemma}

\begin{proof}
The cycles $\Gamma_k(x)$ are pairwise edge-disjoint, so their weights are independent.
For $k\le2r$, $\E\aJ(\Gamma_k(x))=8k\,m_1\le16r\,m_1$, and $m_1>0$ because $\Pp(J=0)=0$; Markov's inequality gives $\Pp(\aJ(\Gamma_k(x))>Mr)\le16rm_1/(16e\,m_1r)=1/e$.
Each of $I_r$ and $O_r$ has $\lfloor r/4\rfloor$ elements.
\end{proof}

\section{Proof of Theorem~\texorpdfstring{\ref*{thm:A}}{A}}\label{sec:A}

Write $\nrm{y}_x=\nrm{y-x}$, $Q_k=Q_k(x)$ and $\Gamma_k=\Gamma_k(x)$.

\paragraph{Step 1: the event.}
Let $n_r=\lceil r/2\rceil$ and $G_x(r)=E_1\cap E_2$, where
\begin{align*}
E_1&=\Big\{\min_{k\in I_r}\aJ(\Gamma_k)\le Mr\ \text{ and }\ \min_{k\in O_r}\aJ(\Gamma_k)\le Mr\Big\},\\
E_2&=\big\{\aJ(\pi)\ge an_r\ \text{for every simple dual path $\pi$ with $n_r$ edges lying in } B_x(2r)\big\}.
\end{align*}
Both events are determined by the $|J_e|$ with $e$ lying in $B_x(2r)$.
By Lemma~\ref{lem:squares}, $\Pp(E_1^c)\le2e^{-\lfloor r/4\rfloor}\le2e^{3/4}e^{-r/4}$.
A path as in $E_2$ is a connected set of $n_r$ edges containing its first vertex, one of the $(4r+1)^2$ vertices of $B_x(2r)$, so Lemma~\ref{lem:animal} gives $\Pp(E_2^c)\le(4r+1)^2e^{-2n_r}\le(4r+1)^2e^{-r}$.
The function $r\mapsto(4r+1)^2e^{-3r/4}$ is decreasing for $r\ge3$ and is below $2.7$ at $r=8$.
Hence $\Pp(G_x(r)^c)\le(2e^{3/4}+2.7)e^{-r/4}\le9e^{-r/4}$.

From now on we work on $G_x(r)$ and fix $\sigma$ minimal in $B_x(2r)$.

\paragraph{Step 2: two cheap squares.}
Choose $s\in I_r$ and $t\in O_r$ with $\aJ(\Gamma_s)\le Mr$ and $\aJ(\Gamma_t)\le Mr$.
Then
\begin{equation}\label{eq:gap}
t-s\ge(2r-\lfloor r/4\rfloor+1)-(r+\lfloor r/4\rfloor-1)=r-2\lfloor r/4\rfloor+2\ge\tfrac r2+2 .
\end{equation}

\paragraph{Step 3: segments between the squares.}
Let $\pi_1,\dots,\pi_m\subseteq U$ be pairwise edge-disjoint crossings of $A_x(r,2r)$.
Fix one, $\pi=(u_0,\dots,u_\ell)$, so $\nrm{u_0}_x\le r\le s$ and $\nrm{u_\ell}_x\ge2r\ge t$.
Let $j$ be the last index with $\nrm{u_j}_x\le s$, and $j'$ the first index after $j$ with $\nrm{u_{j'}}_x\ge t$.
A step of a dual path changes $\nrm{\cdot}_x$ by at most $1$, so $\nrm{u_j}_x=s$, $\nrm{u_{j'}}_x=t$, and $s<\nrm{u_i}_x<t$ for $j<i<j'$.
Since $j'-j\ge t-s\ge2$, every edge of the subpath $\pi'=(u_j,\dots,u_{j'})$ has an endpoint of norm strictly between $s$ and $t$, so $\pi'$ has no edge in $\Gamma_s\cup\Gamma_t$ (these are exactly the edges joining two vertices of norm $s$, respectively $t$).
Thus $\pi'\subseteq U$ is a simple path lying in $B_x(t)$, from a point of $Q_s$ to a point of $Q_t$, with at least $t-s\ge r/2+2$ edges by \eqref{eq:gap}.
Applying this to each $\pi_i$ gives pairwise edge-disjoint segments $\pi'_i$ from $y_i\in Q_s$ to $y'_i\in Q_t$.

\paragraph{Step 4: an even set.}
Let $m'=2\lfloor m/2\rfloor$ and $\Pi=\pi'_1\cup\dots\cup\pi'_{m'}$, a disjoint union of edge sets.
Then $\partial\Pi$ is the symmetric difference of the sets $\{y_i,y'_i\}$, $i\le m'$, so $\partial\Pi\cap Q_s$ is the symmetric difference of the $m'$ singletons $\{y_i\}$ and has even size; likewise $\partial\Pi\cap Q_t$.
Lemma~\ref{lem:arc} with weights $|J|$ gives $X_S\subseteq\Gamma_s$ and $X_T\subseteq\Gamma_t$ with
\[
\partial X_S=\partial\Pi\cap Q_s,\quad\partial X_T=\partial\Pi\cap Q_t,\quad \aJ(X_S)\le\tfrac12\aJ(\Gamma_s),\quad\aJ(X_T)\le\tfrac12\aJ(\Gamma_t).
\]
The sets $\Pi$, $X_S$, $X_T$ are pairwise disjoint, and $C=\Pi\cup X_S\cup X_T$ satisfies $\partial C=\partial\Pi\symdiff\partial X_S\symdiff\partial X_T=\partial\Pi\setminus(Q_s\cup Q_t)=\emptyset$.
So $C$ is a finite even set lying in $B_x(t)$.

\paragraph{Step 5: minimality.}
Since $t\le2r$, $\sigma$ is minimal in $B_x(t)$, and Lemma~\ref{lem:gs}(b) gives $\aJ(C\cap U)\le\aJ(C\setminus U)$.
As $\Pi\subseteq C\cap U$ and $C\setminus U\subseteq X_S\cup X_T$,
\[
\aJ(\Pi)\le\aJ(X_S)+\aJ(X_T)\le\tfrac12\big(\aJ(\Gamma_s)+\aJ(\Gamma_t)\big)\le Mr .
\]
By Lemma~\ref{lem:cut}, this is the energy comparison for flipping the region enclosed by $C$, a deterministic, local form of the region flips of \cite[proof of Thm.~26]{Tes} and \cite[\S2.5]{BT}.

\paragraph{Step 6: counting.}
Each $\pi'_i$ has at least $r/2+2\ge n_r$ edges; its first $n_r$ edges form a simple path lying in $B_x(2r)$, which by $E_2$ weighs at least $an_r\ge ar/2$.
The segments are edge-disjoint, so $m'ar/2\le\aJ(\Pi)\le Mr$, whence $m'\le\lfloor2M/a\rfloor$ and $m\le m'+1\le K$.
This proves $N_x(r)\le K$ for every $\sigma$ minimal in $B_x(2r)$, on $G_x(r)$. \qed

\medskip
The coverage statements (i)--(iii) follow from the next two remarks; (i) holds because a ground state is minimal in every box.

\begin{remark}[Bounded couplings and $\pm J$]\label{rem:bounded}
If $\delta\le|J_e|\le\lambda_+$ for all $e$, take $s=r$ and $t=2r$ in Step~2 for any $r\ge2$, so that $t-s\ge2$.
Each segment has at least $r$ edges, and Steps~3--5 give $m'\delta r\le\frac12(8r+16r)\lambda_+$, so $N_x(r)\le1+\lfloor12\lambda_+/\delta\rfloor$ for every $\sigma$ minimal in $B_x(2r)$, deterministically.
For $|J|\equiv1$ this is $N_x(r)\le13$ for all $r\ge2$, with $G_x(r)$ the sure event.
The proofs in Section~\ref{sec:B} use Theorem~\ref{thm:A} only through its conclusion on $G_x(r)$, so for $\pm J$ couplings they hold with $K=13$.
Example~\ref{ex:four} shows that $13$ cannot be replaced by a number below $4$.
\end{remark}

\begin{remark}[Finite volume]\label{rem:finite}
Let $\Lambda\subset\Z^2$ be finite with $\Lambda\supseteq\Lambda_x:=\{z:\nrm{z-x}<2r+1\}$, and let
\[
H_\Lambda(\sigma)=-\sum_{b=\{z,z'\}\subseteq\Lambda}J_{b^*}\sigma_z\sigma_{z'}-\sum_{z\in\Lambda,\,z'\notin\Lambda,\,z\sim z'}J_{\{z,z'\}^*}\sigma_z\tau_{z'},
\]
with a boundary condition $\tau$ that may depend on $J$, the second sum being absent for free boundary conditions.
If $\sigma\in\{\pm1\}^\Lambda$ minimises $H_\Lambda$ and $A\subseteq\{z:\nrm{z-x}<2r\}$, every primal edge with an endpoint in $A$ has both endpoints in $\Lambda_x\subseteq\Lambda$, so $H_\Lambda(\sigma^A)-H_\Lambda(\sigma)$ is given by \eqref{eq:dH} and is nonnegative.
Thus any extension of $\sigma$ to $\Z^2$ is minimal in $B_x(2r)$, and its unsatisfied set agrees on the edges in $B_x(2r)$ with that of the finite system.
On a torus $\Z^2/L\Z^2$ with $L\ge4r+4$, the set $\Lambda_x$ maps injectively into the torus, and every torus edge at a point of $\{z:\nrm{z-x}<2r\}$ is the image of an edge of $\Z^2$ with both endpoints in $\Lambda_x$; so the same argument applies with periodic boundary conditions.
For antiperiodic boundary conditions the Hamiltonian uses the couplings $\tilde J_e=-J_e$ for the dual edges $e$ of a fixed seam, a non-contractible simple cycle of the dual torus (equivalently, the primal edges crossed by it carry the reversed couplings), and $\tilde J_e=J_e$ otherwise; we define $U$ and $F$ with $\tilde J$.
Each plaquette has zero or two of its four dual edges on the seam, so $F(\tilde J)=F(J)$.
The proof of Theorem~\ref{thm:A} uses the signs of the couplings only through $U$, and the event $G_x(r)$ only through $|\tilde J|=|J|$, so it applies verbatim with $\tilde J$ in place of $J$.
\end{remark}

\begin{remark}[Metastates]\label{rem:meta}
By Lemmas~\ref{lem:cut} and~\ref{lem:gs}(a), $\sigma$ is minimal in $B_x(2r)$ exactly when $\aJ(C\cap U)\le\aJ(C\setminus U)$ for every even $C$ lying in $B_x(2r)$; for fixed $J$ this is a condition on the finitely many variables $\1\{e\in U\}$, $e$ in $B_x(2r)$.
A zero-temperature metastate in the sense of Newman and Stein \cite[\S2.1]{NS01} (see also \cite{AW,NS97}) is a probability measure $\kappa_J$ on infinite-volume ground-state configurations, described by their unsatisfied sets, whose cylinder probabilities are limits of the empirical frequencies of finite-volume ground states in squares $S_{L_j}$ \cite[(2), p.~3]{NS01}.
By Remark~\ref{rem:finite} every finite-volume ground state in a square containing $\Lambda_x$ satisfies the condition, so it has $\kappa_J$-probability $1$, and a cylinder condition of full measure holds on the whole support of $\kappa_J$.
The same argument applies to any limit of finite-volume ground states in growing domains.
\end{remark}

\section{Partner distances}\label{sec:B}

All results of this section rest on one deterministic lemma.
It is stated for a general dual graph, so that it covers finite volume, where $U$ need not be a forest.

\begin{lemma}[Long trails give disjoint crossings]\label{lem:tile}
Let $c\in\Zs$ and let $r\ge8$ be an integer.
Let $G^*$ be a locally finite multigraph that contains the vertices of $B_c(2r)$, in which every edge at a vertex of $B_c(2r-1)$ is a dual-lattice edge lying in $B_c(2r)$.
Let $U\subseteq E(G^*)$ coincide, on the dual edges lying in $B_c(2r)$, with the unsatisfied set of a configuration $\sigma$ minimal in $B_c(2r)$, and assume that no coupling on these edges vanishes.
Fix a transition system for $U$ in $G^*$, and let $P\subseteq B_c(r)$ be a set of odd-degree vertices of $U$ whose trails, followed from them, visit a vertex outside $B_c(2r-1)$.
Then $|P|\le N_c(r;J,\sigma)$; in particular $|P|\le K$ on $G_c(r)$.
\end{lemma}

\begin{proof}
For $p\in P$, follow the trail of $p$ from $p$ up to its first vertex outside $B_c(2r-1)$; call this walk $\omega_p$.
Its last vertex is a neighbour of a vertex of $B_c(2r-1)$, hence lies in $Q_{2r}(c)$, and all edges of $\omega_p$ are dual-lattice edges lying in $B_c(2r)$.
Consecutive edges of $\omega_p$ are distinct, and by Lemma~\ref{lem:gs}(d) the edges of $U$ lying in $B_c(2r)$ form a forest, so the argument of Lemma~\ref{lem:trails} shows that $\omega_p$ is a simple path: it is a crossing of $A_c(r,2r)$ contained in $U$.

Distinct trails are edge-disjoint, and each edge occurs at most once on a trail.
A trail has at most two endpoints, so if $p\ne p'$ in $P$ lie on the same trail, it is a finite walk $(u_0,\dots,u_L)$ with $u_0=p$ and $u_L=p'$.
Then $\omega_p$ uses the edges $u_iu_{i+1}$ with $i<\alpha$, where $\alpha$ is the first index with $u_\alpha\notin B_c(2r-1)$, and $\omega_{p'}$ uses those with $i\ge\beta$, where $\beta$ is the last such index.
As $\alpha\le\beta$, these are disjoint.
Hence the $\omega_p$, $p\in P$, are pairwise edge-disjoint crossings in $U$, and $|P|\le N_c(r)$.
The last claim is Theorem~\ref{thm:A}.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref*{thm:B}}{B}}
Almost surely no coupling vanishes and $\sigma$ is a ground state, so $U$ is a forest (Lemma~\ref{lem:gs}(d)) and Lemma~\ref{lem:trails} applies.
Fix $R\ge64$ and let $r=\lfloor R/8\rfloor\ge8$.
Let $Z=\#\{p\in F\cap B_o(r):\ D(p)\ge R\}$.
If $D(p)\ge R$, the trail of $p$ visits a vertex $v$ with $\nrm{v-p}\ge R\ge8r$ (a supremum of integers that is at least $R$ is attained or infinite), and then $\nrm{v-o}\ge7r$, so $v\notin B_o(2r-1)$.
Lemma~\ref{lem:tile} with $G^*=\Zs$ gives $Z\le K$ on $G_o(r)$.
Since always $Z\le(2r+1)^2$, Theorem~\ref{thm:A} gives
\[
\E Z\le K+(2r+1)^2\,\Pp(G_o(r)^c)\le K+9(2r+1)^2e^{-r/4}.
\]
By translation invariance $\Pp(p\in F,D(p)\ge R)=q_R:=\Pp(o\in F,D(o)\ge R)$ for every $p\in\Zs$, so $\E Z=(2r+1)^2q_R$ and
\[
q_R\le\frac{K}{(2r+1)^2}+9e^{-r/4}.
\]
This is the counting step of \cite[proof of Thm.~37]{HJW}.
Now $r>R/8-1$, so $2r+1>R/4-1\ge R/8$ and $K(2r+1)^{-2}\le64KR^{-2}$.
Also $9e^{-r/4}\le9e^{1/4}e^{-R/32}$, and $\max_{R>0}R^2e^{-R/32}=(64/e)^2<554.4$, so $9e^{-r/4}\le9e^{1/4}\cdot554.4\,R^{-2}<6500R^{-2}$.
For $1\le R<64$, $q_R\le1\le4096R^{-2}\le\Cs R^{-2}$.
This proves \eqref{eq:tail}.

Letting $R\to\infty$ gives $\Pp(o\in F,D(o)=\infty)=0$.
A trail that is a ray starts at some $p\in F$ with $D(p)=\infty$; by translation invariance and countability, almost surely there is none.
Finally, for $\alpha>0$,
\[
\E[D(o)^\alpha;\,o\in F]\le1+\int_1^\infty\alpha R^{\alpha-1}\,\Pp(o\in F,D(o)\ge R)\,dR\le1+\alpha\Cs\int_1^\infty R^{\alpha-3}\,dR<\infty
\]
for $\alpha<2$, and the case $\alpha\le0$ is trivial since $D\ge1$. \qed

\begin{remark}[Examples of trail decompositions]\label{rem:examples}
If $(J,\sigma)$ has a translation-invariant law, a transition system chosen by a deterministic translation-covariant local rule, or by independent uniform choices at each vertex (independent of $(J,\sigma)$), gives a translation-invariant law of $(J,\sigma,\Tr)$.
On a finite component $T$ of $U$ the second choice gives the uniform edge-disjoint pairing of the odd vertices of $T$.
Indeed, every edge $e$ of the tree $T$ splits it into two subtrees, and the degrees in $T$ of the vertices of either subtree sum to an odd number, so each side contains an odd number of odd vertices.
Hence for every perfect matching of the odd vertices an odd number of matched pairs is separated by $e$; if the tree paths of the pairs are pairwise edge-disjoint, every edge lies on exactly one of them.
These paths then pair up the edges at every vertex, leaving one edge at each odd vertex, which is a transition system with these paths as trails.
Together with Lemma~\ref{lem:trails} this gives a bijection between transition systems on $T$ and edge-disjoint pairings of its odd vertices.
\end{remark}

\begin{remark}[Existence of invariant laws]\label{rem:exist}
Translation-invariant laws of $(J,\sigma)$ as in Theorems~\ref{thm:B} and~\ref{thm:E} can be obtained, as in \cite[\S1.2, p.~3]{BT}, as subsequential limits of torus ground states.
For $n\ge1$ let $J^{(n)}$ be i.i.d.\ couplings with the law of $J$ on the dual edges of the torus $\Z^2/(2n+1)\Z^2$, let $\sigma_n$ be chosen uniformly among the ground states of the torus with periodic boundary conditions given $J^{(n)}$, and let $(\bar J_n,\bar\sigma_n)$ be the periodic extension of $(J^{(n)},\sigma_n)$ to $\Z^2$.
Its law is invariant under the translations of $\Zs$ by $\Z^2$, because the torus translations preserve the law of $J^{(n)}$ and map the uniform choice for $J^{(n)}$ to the uniform choice for the translated couplings; and the restriction of $\bar J_n$ to the dual edges lying in any box $B_x(n-1)$ is i.i.d.\ with the law of $J$.
Since $\{\pm1\}^{\Z^2}$ is compact and every coordinate of $\bar J_n$ has the law of $J$, the sequence of laws is tight, and every subsequential limit is the law of a pair $(J,\sigma)$ that is translation invariant, with $J$ i.i.d.\ with the given law.
By Remark~\ref{rem:finite} with periodic boundary conditions, $\bar\sigma_n$ is minimal in $B_x(2r)$ for the couplings $\bar J_n$ whenever $2n+1\ge4r+4$; since every finite $A\subset\Z^2$ lies in some $\{z:\nrm{z-x}<2r\}$, the event $\{\Delta H_{\bar\sigma_n}(A)\ge0\}$ has probability $1$ for all large $n$.
This event is a closed condition on $(J,\sigma)$, since $\Delta H_\sigma(A)$ is a continuous function of finitely many coordinates, so it has probability $1$ under the limit; taking the countably many finite $A$ together, the limit is supported on ground states.
By Theorem~\ref{thm:E}, under the hypotheses of Theorem~\ref{thm:B} every component of $U$, and hence every trail, is almost surely finite.
\end{remark}

\subsection{Proof of Theorem~\texorpdfstring{\ref*{thm:Bp}}{B'}}
Fix an integer $r\ge8$ and tile $\Zs$ by the boxes $B_c(r)$, $c\in o+(2r+1)\Z^2$.
For such $c$ let $X_c=\1\{G_c(r)^c\}$; the events $G_c(r)$ are translates of $G_o(r)$.
On the event that no coupling vanishes, for every ground state $\sigma$, every trail decomposition and every $R$ with $\lfloor R/8\rfloor=r$, Lemma~\ref{lem:tile} applied as in the proof of Theorem~\ref{thm:B} gives
\begin{equation}\label{eq:tilebound}
Z_c:=\#\{p\in F\cap B_c(r):\ D(p)\ge R\}\le K+(2r+1)^2X_c .
\end{equation}
Split the centres into the $9$ classes $o+(2r+1)(\xi+3\Z^2)$, $\xi\in\{0,1,2\}^2$.
Within a class, distinct centres are at $\ell^\infty$-distance at least $6r+3>4r$, so the boxes $B_c(2r)$ are vertex-disjoint and the $X_c$ are i.i.d.\ Bernoulli variables with mean $q=\Pp(G_o(r)^c)\le9e^{-r/4}$.
For each class let $\mathcal C_\xi(L)$ be the set of its centres $c$ with $B_c(r)\cap B_o(L)\ne\emptyset$, and $n_L=|\mathcal C_\xi(L)|$, which is at least of order $L^2/r^2$.
For i.i.d.\ centred variables $Y_c$ with $|Y_c|\le1$, $\E(\sum Y_c)^4\le3n_L^2$, so $\Pp(|n_L^{-1}\sum(X_c-q)|>\varepsilon)\le3\varepsilon^{-4}n_L^{-2}$, which is summable in $L$.
By Borel--Cantelli, almost surely $n_L^{-1}\sum_{c\in\mathcal C_\xi(L)}X_c\to q$ for each class.
Since $(2r+1)^2|\mathcal C_\xi(L)|/(2L+1)^2\to1/9$, summing \eqref{eq:tilebound} over the tiles meeting $B_o(L)$ gives, almost surely,
\[
\limsup_{L\to\infty}(2L+1)^{-2}\#\{p\in F\cap B_o(L):\ D(p)\ge R\}\le\frac{K}{(2r+1)^2}+q\le\frac{K}{(2r+1)^2}+9e^{-r/4}.
\]
The almost-sure event depends on $r$ only, so intersecting over $r\ge8$ (and with the event that no coupling vanishes) makes the bound hold simultaneously for all $R\ge64$, all ground states and all trail decompositions.
The arithmetic in the proof of Theorem~\ref{thm:B} bounds the right side by $\Cs R^{-2}$. \qed

\subsection{Proof of Corollary~\texorpdfstring{\ref*{cor:C}}{C}}
If $r\le8$ then $9e^{-r/4}\ge9e^{-2}>1$, and the bound exceeds $(2r+1)^2=|B_c(r)|$, so there is nothing to prove.
Let $r\ge9$.
The dual graph $G^*$ of the system (the dual torus, or for a box its dual graph with or without an outer face) contains $B_c(2r)$ with its dual-lattice edges: the four corners of every unit square centred in $B_c(2r)$ have norm at most $2r+\frac12$ and are free spins, and the neighbours of a vertex of $B_c(2r-1)$ lie in $B_c(2r)$.
By Remark~\ref{rem:finite}, on the dual edges lying in $B_c(2r)$ the set $U$ is the unsatisfied set of a configuration minimal in $B_c(2r)$ (with $\tilde J$ for antiperiodic boundary conditions).
If $p\in F\cap B_c(r)$ has $D(p)\ge R\ge8r$, its trail visits the outer face or a vertex at distance at least $8r$ from $p$; the vertices of $B_c(2r-1)$ are at distance at most $3r$ from $p$, also on the torus, so the trail leaves $B_c(2r-1)$.
Lemma~\ref{lem:tile} shows that on $G_c(r)$ the count is at most $K$ for every ground state and every trail decomposition, and it is always at most $(2r+1)^2$.
Taking expectations and using Theorem~\ref{thm:A} gives the claim.
The proof uses only the initial segments of the trails up to their first vertex at distance $2r$ from $c$, which are simple by minimality; trails need not be simple elsewhere. \qed

\subsection{Proof of Corollary~\texorpdfstring{\ref*{cor:D}}{D}}
Since $\sum_{r\ge8}9e^{-r/4}<\infty$, by Borel--Cantelli there is almost surely $r_1(J)$ such that $G_o(r)$ holds for all $r\ge r_1$; also almost surely no coupling vanishes.
On this event let $\sigma$ be a ground state and suppose that the forest $U$ has $K+1$ pairwise inequivalent rays $\rho_1,\dots,\rho_{K+1}$.
In a forest, two rays with infinitely many common vertices share a tail: if $y$ and $z$ are common vertices, the segments of both rays between $y$ and $z$ are the unique tree path from $y$ to $z$, and choosing common vertices with increasing indices on both rays shows that the rays agree from the first of them on.
Hence $\rho_i\cap\rho_j$ is finite for $i\ne j$, and removing finite initial segments we may assume the rays pairwise vertex-disjoint.
Take $r\ge r_1$ with all their starting points in $B_o(r)$.
Each ray is an infinite simple path, so its initial segment up to its first vertex of norm at least $2r$ is a crossing of $A_o(r,2r)$.
These $K+1$ crossings are vertex-disjoint, hence edge-disjoint, contradicting $N_o(r)\le K$.
Every infinite component of the locally finite forest $U$ contains a ray by König's lemma, so there are at most $K$ infinite components. \qed

\section{The bridge budget and geodesics}\label{sec:bridge}

\begin{proof}[Proof of Proposition~\ref{prop:bridge}]
Write $\nrm{y}_x=\nrm{y-x}$, $Q_t=Q_t(x)$, $\Gamma_t=\Gamma_t(x)$, let $W^+=W\cup\Gamma_t$ and let $I=\{z\in\Z^2:\nrm{z}_x\le t-\frac12\}$.
Partition $I$ into \emph{classes}: the connected components of the graph on $I$ whose edges are the primal edges $b$ with both endpoints in $I$ and $b^*\notin W^+$.

\emph{Boundaries of classes.}
Let $A$ be a class and $b=\{z,z'\}\in\dE A$ with $z\in A$.
If $z'\notin I$, then $\nrm{z}_x=t-\frac12$ and $\nrm{z'}_x=t+\frac12$, and $b^*$ joins two vertices of norm $t$, so $b^*\in\Gamma_t$.
If $z'\in I$, then $b^*\in W^+$, for otherwise $z'$ would belong to the class of $z$.
So $C_A:=\{b^*:b\in\dE A\}\subseteq W^+$.
Since $A\subseteq\{z:\nrm{z}_x<t\}$ and $\sigma$ is minimal in $B_x(t)$, Lemma~\ref{lem:gs}(a) gives $\aJ(C_A\cap U)\le\aJ(C_A\setminus U)$.
As $W\subseteq U$ and $C_A\subseteq W\cup\Gamma_t$, we have $C_A\cap W\subseteq C_A\cap U$ and $C_A\setminus U\subseteq C_A\cap\Gamma_t$, hence
\begin{equation}\label{eq:perclass}
\aJ(C_A\cap W)\le\aJ(C_A\cap\Gamma_t).
\end{equation}

\emph{Each edge of $\Gamma_t$ lies in exactly one $C_A$.}
An edge of $\Gamma_t$ is crossed by a primal edge with exactly one endpoint in $I$ (of norm $t-\frac12$, the other of norm $t+\frac12$), and that endpoint lies in exactly one class.

\emph{Each edge of $W$ lies in exactly two $C_A$.}
Let $e\in W$.
Since $e$ lies in $B_x(t)$ but not in $\Gamma_t$, it has an endpoint of norm at most $t-1$, and the primal edge $b=e^*=\{z,z'\}$ then has both endpoints in $I$.
Let $\beta$ be one of the paths defining $W$ with $e\in\beta$, with endpoints $y_1\ne y_2$ in $Q_t$, and let $\alpha\subseteq\Gamma_t$ be an arc from $y_1$ to $y_2$.
Then $\gamma=\beta\cup\alpha$ is a disjoint union with $\partial\gamma=\{y_1,y_2\}\symdiff\{y_1,y_2\}=\emptyset$, it lies in $B_x(t)$, $\gamma\subseteq W^+$, and $e\in\gamma$.
Lemma~\ref{lem:cut} gives $A_\gamma\subseteq I$ with $\dE A_\gamma=\{b':b'^*\in\gamma\}$.
The indicator of $A_\gamma$ is constant along every primal edge in $I$ not crossing $W^+$, so it is constant on classes; but $b\in\dE A_\gamma$, so $z$ and $z'$ lie in different classes, and $e$ lies in exactly the two sets $C_A$ of these classes.

Summing \eqref{eq:perclass} over the finitely many classes gives $2\aJ(W)\le\aJ(\Gamma_t)$.
The classes are the regions of the square cut out by $W$, as in the region flips of \cite[proof of Thm.~26]{Tes} and \cite[\S2.5]{BT}.
Tessler sums the region inequalities over all regions in the same way \cite[proof of Thm.~26, pp.~27--28]{Tes}, while \cite[\S2.5]{BT} flip one colour class; Proposition~\ref{prop:bridge} records the resulting inequality deterministically for every configuration minimal in the box.
\end{proof}

For a tripod (three unsatisfied legs from a point inside the square to $Q_t$), the per-class inequalities \eqref{eq:perclass} say that any two legs together weigh at most the arc of $\Gamma_t$ between their endpoints that avoids the third leg.

\begin{proof}[Proof of Proposition~\ref{prop:geo}]
If $u=v$ there is nothing to prove.
Otherwise $C=\beta\symdiff\beta'$ satisfies $\partial C=\{u,v\}\symdiff\{u,v\}=\emptyset$, so it is a finite even set, lying in $B_x(\rho)$ in the second case.
By Lemma~\ref{lem:gs}(b), $\aJ(C\cap U)\le\aJ(C\setminus U)$.
Since $\beta\subseteq U$, we have $\beta\setminus\beta'\subseteq C\cap U$ and $C\setminus U\subseteq\beta'\setminus\beta$, so $\aJ(\beta\setminus\beta')\le\aJ(\beta'\setminus\beta)$.
Add $\aJ(\beta\cap\beta')$ to both sides.
\end{proof}

\section{Finite components}\label{sec:E}

Throughout this section $(J,\sigma)$ is as in Theorem~\ref{thm:E}; almost surely no coupling vanishes and $U$ is a forest.
For an integer $t\ge1$ let $W_t$ be the set $W$ of Proposition~\ref{prop:bridge} for the box $B_o(t)$, and write $\nrm{y}=\nrm{y-o}$, $Q_t=Q_t(o)$, $\Gamma_t=\Gamma_t(o)$.
The proof has three steps: bridges carry $O(t)$ edges (Lemma~\ref{lem:Wsize}); there are no bi-infinite paths (Lemma~\ref{lem:nobi}); and a one-ended forest would put of order $t\log t$ vertices on bridges (Lemma~\ref{lem:mtp} and the final count).

\begin{lemma}[Bridges carry few edges]\label{lem:Wsize}
For every $t\ge1$, $\E|W_t|\le(12m_1/a)\,t+1$.
\end{lemma}

\begin{proof}
Let $E_{\mathrm{an}}$ be the event that every connected set of dual edges lying in $B_o(t)$, containing a vertex of $Q_t$ and having at least $8t$ edges, has weight at least $a$ times its number of edges.
By Lemma~\ref{lem:animal} and a union bound over the $8t$ vertices of $Q_t$, $\Pp(E_{\mathrm{an}}^c)\le8t\cdot1.16\,e^{-16t}\le16t\,e^{-16t}$.
The set $W_t\cup\Gamma_t$ is connected (each path in $W_t$ ends on $Q_t$), lies in $B_o(t)$, contains $Q_t$, and has $|W_t|+8t$ edges, $W_t$ and $\Gamma_t$ being disjoint.
On $E_{\mathrm{an}}$, Proposition~\ref{prop:bridge} gives
\[
a(|W_t|+8t)\le\aJ(W_t)+\aJ(\Gamma_t)\le\tfrac32\aJ(\Gamma_t),
\]
so $|W_t|\le\frac{3}{2a}\aJ(\Gamma_t)$.
Off $E_{\mathrm{an}}$, $|W_t|$ is at most the number $8t^2+4t$ of dual edges lying in $B_o(t)$.
Hence $\E|W_t|\le\frac{3}{2a}\cdot8t\,m_1+(8t^2+4t)\,16t\,e^{-16t}\le(12m_1/a)t+1$.
\end{proof}

\begin{lemma}[No bi-infinite paths]\label{lem:nobi}
Almost surely $U$ contains no bi-infinite simple path.
\end{lemma}

\begin{proof}
Let $\mathcal P$ be the set of edges of $U$ lying on some bi-infinite simple path in $U$.\footnote{Since $U$ is almost surely a forest, by König's lemma $e\in\mathcal P$ if and only if, for every $n$, each endpoint of $e$ is joined in $U\setminus\{e\}$ to the complement of $B_o(n)$; so $\{e\in\mathcal P\}$ is an event.}
Let $e\in\mathcal P$ lie in $B_o(t-1)$, and let $\pi\subseteq U$ be a bi-infinite simple path through $e$.
Both halves of $\pi$ beyond $e$ are infinite simple paths and leave $B_o(t)$, and the norm changes by at most $1$ per step.
Let $\beta$ be the subpath of $\pi$ between the last vertex of $Q_t$ before $e$ and the first vertex of $Q_t$ after $e$.
Its interior vertices have norm at most $t-1$, so $\beta$ lies in $B_o(t)$, has both endpoints in $Q_t$, has at least three edges, and each of its edges has an endpoint of norm at most $t-1$, hence is not in $\Gamma_t$.
So $\beta\subseteq W_t$ and $e\in W_t$.
This is a deterministic, local form of the first half of \cite[proof of Thm.~26]{Tes} and \cite[\S2.5]{BT}.

The set $\mathcal P$ is a translation-covariant function of $(J,\sigma)$, so $\Pp(e\in\mathcal P)$ equals some $h$ for horizontal and some $h'$ for vertical dual edges $e$.
There are $(2t-1)(2t-2)$ dual edges of each orientation lying in $B_o(t-1)$, so Lemma~\ref{lem:Wsize} gives $(h+h')(2t-1)(2t-2)\le\E|W_t|\le(12m_1/a)t+1$ for all $t$.
Hence $h=h'=0$, and almost surely $\mathcal P=\emptyset$.
\end{proof}

By Lemma~\ref{lem:nobi}, almost surely every vertex $u$ of an infinite component of $U$ is the start of exactly one ray $\rho(u)\subseteq U$.
Existence is König's lemma.
For uniqueness, two distinct rays from $u$ share a finite initial segment ending at some vertex $w$ and then leave $w$ along different edges; in a forest their continuations never meet again, so together they form a bi-infinite simple path.
Let $V_\infty$ be the set of vertices of infinite components and $\eta=\Pp(o\in V_\infty)$.
For $u\in V_\infty$ and $n\ge1$ let $f_n(u)$ be the first vertex $v$ of $\rho(u)$ with $\nrm{v-u}=n$; it exists because $\rho(u)$ is an infinite simple path and the norm changes by at most $1$ per step.
For a unit vector $\epsilon\in\{\pm e_1,\pm e_2\}$, a dual vertex $v$ and $n\ge1$, let
\[
\mathcal E^\epsilon_{v,n}=\big\{\exists\,u\in V_\infty:\ f_n(u)=v,\ \langle u-v,\epsilon\rangle=n\big\}.
\]
By translation invariance $\eta^\epsilon_n:=\Pp(\mathcal E^\epsilon_{v,n})$ does not depend on $v$.

\begin{lemma}[Mass transport]\label{lem:mtp}
For every $n\ge1$, $\sum_\epsilon \eta^\epsilon_n\ge \eta/(2n+1)$.
\end{lemma}

\begin{proof}
Let every $u\in V_\infty$ send unit mass to $f_n(u)$: $m(u,v)=\1\{u\in V_\infty,\ f_n(u)=v\}$.
By translation invariance $g(y):=\E\,m(o,o+y)$ satisfies $\E\,m(u,v)=g(v-u)$, so
\[
\sum_v\E\,m(o,v)=\sum_{y\in\Z^2}g(y)=\sum_u\E\,m(u,o),
\]
which is the mass-transport principle on $\Z^2$ \cite[\S3]{BLPS}.
The left side is $\eta$.
Every $u$ with $f_n(u)=o$ satisfies $\nrm{u-o}=n$, hence $\langle u-o,\epsilon\rangle=n$ for some $\epsilon$, and for each $\epsilon$ there are $2n+1$ such points $u$.
So the mass received by $o$ is at most $(2n+1)\sum_\epsilon\1\{\mathcal E^\epsilon_{o,n}\}$, and the right side is at most $(2n+1)\sum_\epsilon \eta^\epsilon_n$.
\end{proof}

This is the mass transport of Tessler \cite[Claim~15 and Thm.~22, pp.~18--21]{Tes}; it gives the bound that \cite[Thm.~2.16]{BT} takes from \cite{BZZ}.
Summing over the four directions, as in \cite[proof of Lemma~2.15]{BT}, avoids the rotation invariance assumed in \cite[Thm.~22]{Tes}; Tessler remarks that this assumption is not necessary \cite[p.~21]{Tes} and sums over the four directions himself in \cite[(3.5), p.~29]{Tes}.

\begin{proof}[Proof of Theorem~\ref{thm:E}]
Fix $t\ge2$.
For a unit vector $\epsilon$ let $\epsilon^\perp$ be $\epsilon$ rotated by a quarter turn.
For $1\le n\le t-1$, let $S^\epsilon_n$ be the side of $Q_{t-n}$ facing $\epsilon$ without its corners: the points $v$ with $\langle v-o,\epsilon\rangle=t-n$ and $|\langle v-o,\epsilon^\perp\rangle|\le t-n-1$.
These sets are pairwise disjoint subsets of $B_o(t-1)$, and $|S^\epsilon_n|=2(t-n)-1$.

\emph{Claim: if $v\in S^\epsilon_n$ and $\mathcal E^\epsilon_{v,n}$ occurs, then $v\in V(W_t)$.}
Let $u\in V_\infty$ with $f_n(u)=v$ and $\langle u-v,\epsilon\rangle=n$.
Then $\langle u-o,\epsilon\rangle=t$, so $\nrm{u}\ge t$, while $\nrm{v}=t-n\le t-1$.
The ray $\rho(u)$ starts at $u$, passes through $v$, and after $v$ leaves $B_o(t)$.
Let $\beta$ be its subpath between the last vertex of $Q_t$ before $v$ and the first vertex of $Q_t$ after $v$.
As in the proof of Lemma~\ref{lem:nobi}, the interior vertices of $\beta$, among them $v$, have norm at most $t-1$, so $\beta\subseteq U$ is a simple path lying in $B_o(t)$, with both endpoints in $Q_t$, at least two edges, and no edge in $\Gamma_t$; hence $\beta\subseteq W_t$ and $v\in V(W_t)$.

By the claim, the disjointness of the $S^\epsilon_n$ and Lemma~\ref{lem:mtp},
\[
\E|V(W_t)|\ge\sum_{n=1}^{t-1}\sum_\epsilon|S^\epsilon_n|\,\eta^\epsilon_n\ge\sum_{n=1}^{\lfloor t/2\rfloor}\frac{(2t-2n-1)\,\eta}{2n+1}\ge\frac{(t-1)\,\eta}{3}\sum_{n=1}^{\lfloor t/2\rfloor}\frac1n\ge\frac{(t-1)\,\eta}{3}\log\frac t2,
\]
using $2t-2n-1\ge t-1$ and $2n+1\le3n$ for $1\le n\le t/2$.
On the other hand $|V(W_t)|\le2|W_t|$, so Lemma~\ref{lem:Wsize} gives $\E|V(W_t)|\le(24m_1/a)t+2$.
Letting $t\to\infty$ forces $\eta=0$.
By translation invariance $\Pp(v\in V_\infty)=0$ for every $v$, so almost surely $U$ has no infinite component.
\end{proof}

The upper bound $O(t)$ on bridges is where the present proof differs from \cite{Tes,BT}.
There the lower bound of order $t\log t$ is turned into a contradiction by showing that the bridges are heavy and flipping regions of the square; for this Tessler needs couplings with full support \cite[Lemma~27, p.~28]{Tes}, and Berger and Tessler use the Gaussian law through \cite[Lemma~2.5, Cor.~2.6]{BT}.
Here Proposition~\ref{prop:bridge} bounds the bridge weight by the boundary weight for every coupling law, and Lemma~\ref{lem:animal} converts weight into number of edges under $\Pp(J=0)=0$ alone.

\section{Examples, constants and open problems}\label{sec:remarks}

\begin{example}[Four crossings for $\pm J$]\label{ex:four}
Let $x\in\Zs$ and $r\ge1$.
Put $J_e=-1$ on the $8r$ dual edges of the four segments from $x+ru$ to $x+3ru$, $u\in\{\pm e_1,\pm e_2\}$, put $J_e=+1$ elsewhere, and let $\sigma\equiv+1$.
Then $U$ is the union of the four segments and $F=\{x+ru,\ x+3ru\}$.
We claim that $\sigma$ is a ground state.
By Lemmas~\ref{lem:cut} and~\ref{lem:gs}(a), this means $|C\cap U|\le|C\setminus U|$, that is $|U\symdiff C|\ge|U|$, for every finite even $C$; and every finite $X$ with $\partial X=F$ has the form $U\symdiff C$ with $C=U\symdiff X$ even.
Such an $X$ contains four edge-disjoint paths joining the points of $F$ in pairs (remove a path between two points of $F$ in the same component and repeat), so $|X|$ is at least the minimum over perfect matchings of $F$ of the total $\ell^1$-distance.
The $\ell^1$-distances are $2r$ between two inner points, $6r$ between two outer points, $2r$ between $x+ru$ and $x+3ru$, and $4r$ between an inner and an outer point on different axes or directions.
A perfect matching with $k$ inner--inner pairs also has $k$ outer--outer pairs and $4-2k$ inner--outer pairs, so it costs at least $2kr+6kr+(4-2k)2r=8r+4kr\ge8r=|U|$.
Hence $\sigma$ is a ground state.
The four segments are edge-disjoint crossings of $A_x(r,2r)$ in $U$; conversely, a crossing contained in $U$ lies in one segment and uses its edge from norm $2r-1$ to norm $2r$, so no segment carries two edge-disjoint crossings.
Thus $N_x(r)=4$.
In particular the deterministic bound $13$ of Remark~\ref{rem:bounded} cannot be lowered below $4$.
\end{example}

\begin{remark}[Gaussian constants]\label{rem:gauss}
For standard Gaussian couplings, $\E e^{-\theta|J|}=2e^{\theta^2/2}\,\bar\Phi(\theta)\sim\sqrt{2/\pi}/\theta$, where $\bar\Phi$ is the Gaussian tail.
This gives $\theta^*\approx16e^3\sqrt{2/\pi}\approx256$, $a\approx0.0039$, $M=16e\sqrt{2/\pi}\approx34.7$ and $K\approx1.8\times10^4$.
These constants come from crude union bounds and are far from what the geometry suggests.
\end{remark}

\paragraph{Open problems.}
\begin{itemize}
\item \emph{Faster tails.} Is the tail of $D(o)$ in \eqref{eq:tail} faster than $R^{-2}$, for instance exponential? We know no lower bound on it.
\item \emph{Heavy-tailed couplings.} In Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:Bp} and Corollaries~\ref{cor:C}, \ref{cor:D} the moment condition $\E|J|<\infty$ enters only through the cheap squares (Lemma~\ref{lem:squares}), and in Theorem~\ref{thm:E} only through $\E\aJ(\Gamma_t)=8t\,m_1$ in Lemma~\ref{lem:Wsize}. Without it, one would need cheap dual circuits in annuli other than squares.
\item \emph{Positive temperature.} Berger and Tessler's theorem holds at low positive temperature \cite[Thm.~1.5]{BT}. A positive-temperature form of Theorem~\ref{thm:A} would have to control all the flipped sets $C$ at once, as their union bounds over unsatisfied cycles do \cite[Obs.~2.7, Lemma~2.8]{BT}.
\item \emph{Component sizes.} Theorem~\ref{thm:B} bounds trail radii; we have no tail bound for the radius or the size of the components of $U$.
\item \emph{Constants.} Example~\ref{ex:four} shows that the deterministic $\pm J$ constant is at least $4$; the gap to $13$, and the size of $K$ for continuous laws, are open.
\item \emph{Matchings with $\gamma=1$.} Does the rerouting argument bound annulus crossings for locally minimal one-colour matchings of point sets in $\R^2$ with $\gamma=1$, where the quasistability of \cite[Prop.~28]{HJW}, stated for $\gamma<1$, is not available? Combined with the counting of \cite[Thm.~37]{HJW}, such a bound would give a tail of order $x^{-2}$ there.
\end{itemize}

\end{document}